\documentclass[11pt,a4paper]{article}
\usepackage[left=25mm,right=25mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Independent sets and induced bipartite subgraphs in K4-free edge-Ramsey graphs for triangles},pdfauthor={Claudio Mattioni}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand*{\DataDOI}{10.5281/zenodo.25603866}
\newcommand{\Fe}{F_e(3,3;4)}
\title{\vspace{-1.5em}\bfseries Independent sets and induced bipartite subgraphs\\[3pt]
in $K_4$-free edge-Ramsey graphs for triangles}
\author{Claudio Mattioni}
\date{24 December 2026 \quad $\cdot$ \quad Revised 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $G$ be a $K_4$-free graph on $n$ vertices in which every red--blue edge coloring contains a monochromatic triangle. We give a computer-assisted proof that every induced bipartite subgraph of $G$ has at most $n-12$ vertices. Using the sixteen-vertex census of Bikov and Nenov, we also obtain $\alpha(G)\le n-17$, improving their bound by one. The first proof extends colorings of eleven-vertex graphs over two independent sets of arbitrary sizes. The second uses a deletion certificate to cover subgraphs of $1{,}698{,}016$ maximal graphs. As an application, we exclude order $21$ by exchanging independent four-sets and comparing the resulting nine-vertex induced subgraphs. This gives another derivation of $\Fe\ge22$. Yoder and Mackey have announced the stronger bound $\Fe\ge23$.
\end{abstract}

\section{Two vertex deletion bounds}

All graphs are finite, simple and undirected. Write $G\to(3,3)$ if every two-coloring of its edges contains a monochromatic triangle. A red--blue coloring with no such triangle will be called \emph{admissible}. The edge Folkman number $\Fe$ is the smallest order of a $K_4$-free graph $G$ with $G\to(3,3)$. Its finiteness follows from Folkman's theorem~\cite{Folkman}.

Let $e(G)$ denote the number of edges, $\alpha(G)$ the independence number, and $\beta_2(G)$ the largest order of an induced bipartite subgraph. Write $G-S$ for the subgraph induced outside $S$. We study the minimum number of vertices whose deletion leaves a graph with one or two independent color classes.

\begin{theorem}[Computer-assisted]\label{thm:main}
If $G$ is $K_4$-free, $|V(G)|=n$ and $G\to(3,3)$, then
\[
  \boxed{\ \beta_2(G)\le n-12\ } \qquad\text{and}\qquad
  \boxed{\ \alpha(G)\le n-17\ }.
\]
The second inequality uses the sixteen-vertex census of Bikov and Nenov~\cite{BN}.
\end{theorem}

Equivalently, every odd cycle transversal has size at least $12$, and every vertex cover has size at least $17$. The independence bound strengthens Theorem~1.1 of~\cite{BN}, which gives $n-16$. For example, at order $23$ the inequalities allow an independent set of six vertices but exclude two disjoint such sets. There is no restriction on the edges joining the two independent sets beyond $K_4$-freeness.

\begin{theorem}[Application, computer-assisted]\label{thm:order}
Every $K_4$-free graph of order at most $21$ has an admissible coloring. In particular, $\Fe\ge22$.
\end{theorem}

\paragraph{Relation to other work.}
Bikov and Nenov proved $\Fe\ge21$ using a census of graphs whose joins with complete graphs have the Ramsey property~\cite{BN}. We use one published count from their computation in Section~\ref{sec:census}. The proof of the bipartite bound does not require that census. In a preprint dated 21 December 2026, Yoder and Mackey~\cite{YM} report $\Fe\ge23$ by studying the nonneighbors of a vertex. Their Proposition~4 treats eleven-vertex graphs under bounds on independence number, maximum degree, edge count and sizes of neighborhoods. Our eleven-vertex calculation allows every $K_4$-free core and requires the outside vertices to split into two independent sets. Theorem~\ref{thm:order} illustrates a different reduction and makes no claim to a numerical record. Neither proof here invokes the computations of~\cite{YM}.

\paragraph{Proof outline.}
If the complement of an independent set has order $16$, the deletion calculation forces five independent vertices in that complement. Together the two independent sets would leave just $11$ vertices. This connects the two parts of Theorem~\ref{thm:main}. At order $21$, it forces $\alpha(G)=4$. We then pack independent four-sets and compare the edge counts left by different packings. We refer to the induced graph remaining after removing specified independent sets as a \emph{core} or a \emph{residue}, indicating its order when needed.

\section{Extending a coloring over two independent sets}\label{sec:extensions}

Suppose that $G$ is $K_4$-free and has a vertex partition $A,B,V(C)$ with $A$ and $B$ independent and $C$ induced. For $a\in A\cup B$ write $S_a=N_G(a)\cap V(C)$, and call the edges from $a$ to $S_a$ its \emph{rays}. Each $C[S_a]$ is triangle-free. If $ab$ is an edge between the parts then $S_a\cap S_b$ is independent. Both statements follow by completing a $K_4$. The next two tests certify that one admissible coloring of $C$ works for many choices of these sets.

\begin{lemma}[Cut certificate]\label{lem:cut}
Suppose $V(C)=X\mathbin{\dot\cup}Y$ and the edges of $C$ are colored so that all blue edges cross the cut, there is no red triangle, and for every edge $uv$ internal to one part,
\[
  N_{\rm blue}(u)\subseteq N_C(v)\quad\text{or}\quad
  N_{\rm blue}(v)\subseteq N_C(u).
\]
Then $G$ has an admissible coloring.
\end{lemma}
\begin{proof}
All edges between $A$ and $B$ receive red. At $a\in A$ give blue to the rays into $X$. Give red to a ray into $Y$ exactly when its endpoint has a blue neighbor in $S_a\cap X$. At $b\in B$ interchange $X$ and $Y$. Every blue edge inside $S_a$ has an endpoint receiving a red ray. If both endpoints of a red edge $uv$ receive red rays, both lie in $Y$ and each has a blue neighbor in $S_a\cap X$. By the containment condition one of those neighbors is adjacent to both $u$ and $v$, contradicting triangle-freeness of $C[S_a]$. The same proof applies to $B$. Every triangle using an edge from $A$ to $B$ has a blue ray, and the blue edges inside $C$ are bipartite.
\end{proof}

For a fixed cut, one can recover suitable colors by $2$-SAT. Internal edges must be red, so an internal triangle fails immediately. For every internal edge $uv$ and common neighbor $w$ across the cut, require at least one of $uw,vw$ to be blue. For $s,t$ across the cut adjacent respectively to $u$ alone and $v$ alone among these two vertices, forbid both $us$ and $vt$ being blue. These are precisely the two ways the remaining requirements could fail. A supplied coloring can also be tested directly.

\begin{lemma}[Ordered prohibitions]\label{lem:pair}
Fix an admissible coloring of $C$. Assign each ordered pair $(i,j)$ of distinct nonadjacent vertices of $C$ to side $A$ or side $B$. On the assigned side forbid the simultaneous use of a blue ray to $i$ and a red ray to $j$ from the same vertex. If each outside vertex admits a ray coloring satisfying the prohibitions on its side and making no monochromatic triangle with $C$, then $G$ has an admissible coloring.
\end{lemma}
\begin{proof}
Choose the ray colorings independently. If neither color is possible for $ab$ between the parts, some common target $i$ receives two blue rays and another $j$ receives two red rays. These targets are distinct and nonadjacent. The prohibition for $(i,j)$ fails on its assigned side, a contradiction. The remaining choices for edges between the parts are independent because a triangle contains at most one such edge.
\end{proof}

\paragraph{Checking the quantifiers.}
A ray assignment for a set restricts to any subset. Thus it suffices to check a covering collection of triangle-free sets, for instance all inclusion-maximal ones. Under the \emph{additional} assumption $\alpha(G)\le4$, a neighborhood must meet every independent four-set of $C$. One may then discard maximal sets missing such a four-set. This filter is absent from the general bipartite bound. For fixed colors, each edge $ij$ in a neighborhood forbids both rays having its color. This and each ordered prohibition give clauses of length two.

When $|A|\le4$ a family of certificates can replace one certificate. Require each member to serve all neighborhoods on side $B$. For a maximal neighborhood $S$ on side $A$ let $D(S)$ consist of members that fail on $S$. Check that no union of at most four sets $D(S)$ covers the family. To test for a cover, pick a surviving member and branch on every $S$ that would remove it. Any cover must include such a set. The test stops at depth four. Enlarging the actual neighborhoods to maximal ones leaves a single member serving all of them, including repetitions. The coloring of $C$ used by different members need not be the same.

\section{A reduction to sixteen vertices}
\label{sec:census}

The following reduction uses the census of Bikov and Nenov \cite{BN}, specifically the maximal-graph count in the proof of their Theorem~1.2, together with the local certificate described below.

\begin{lemma}\label{lem:sixteen}
Let $G$ be a $K_4$-free graph with $G\to(3,3)$, and let $A$ be an independent set such that $|V(G)\setminus A|=16$. Then $\alpha(G-A)\geq 5$.
\end{lemma}

\begin{proof}
Put $H=G-A$ and suppose that $\alpha(H)\leq 4$. Add edges inside $H$ until no further such edge can be added while keeping the whole graph $K_4$-free. Retain the names $G$ and $H$ for the resulting graphs. The set $A$ remains independent and $G\to(3,3)$ remains true. Every nonedge $xy$ of $H$ has a common neighbor in $H$. Indeed, adding $xy$ to $G$ creates a $K_4$ whose other two vertices are adjacent, and at most one of them lies in $A$.

The cone $K_1+H$, formed by adding one universal vertex, arrows $(3,3)$. If $A$ is nonempty, identify all of $A$ with the cone vertex. This is a graph homomorphism, so an admissible coloring of the cone pulls back to one of $G$. If $A$ is empty, the same conclusion follows from $G=H\subseteq K_1+H$.

Call a $16$-vertex graph \emph{eligible} if it is $K_4$-free, has independence number at most $4$, has a common neighbor for every nonedge and has a cone that arrows $(3,3)$. The graph $H$ is eligible. Complete it to a maximal $K_4$-free graph $P$ on the same vertex set. Eligibility persists under such additions. This completion concerns $H$ alone and need not preserve $K_4$-freeness of the enlarged graph on $V(G)$.

The sole external enumeration input is the equality
\[
  \bigl|\mathcal L_{\max}(16\mathbin{;}1\mathbin{;}\le4)\bigr|=1{,}698{,}016
\]
from the proof of Theorem~1.2 in~\cite{BN}, p.~45. It counts isomorphism classes of maximal $K_4$-free graphs on sixteen vertices, with independence number at most four, whose cone arrows $(3,3)$. Every nonedge in a maximal $K_4$-free graph has two adjacent common neighbors, so these are precisely the maximal eligible graphs. Using the count with independence number \emph{at most} four avoids assuming a separate exclusion for smaller independence numbers.

The local calculation verifies the following finite assertion. For every eligible $H$ contained in one of these maximal graphs $P$, there is an admissible coloring of $H$ that extends over a new vertex with any prescribed triangle-free neighborhood in $H$. The coloring may depend on $H$, but works for all such neighborhoods simultaneously. Applying it to the independent vertices of $A$ gives an admissible coloring of $G$, since each neighborhood in $H$ is triangle-free and no triangle contains two vertices of $A$. This is the desired contradiction. It remains to describe the verification of the finite assertion.

\smallskip
\noindent\textit{The local data and the extension test.}
The supplied root files contain $1{,}698{,}016$ graphs $P$ and an admissible coloring of each. The verifier checks the graph rows for symmetry and absence of loops, checks $K_4$-freeness and maximality, tests $\alpha(P)=4$, tests its cone, and checks its coloring. It also checks that the roots are pairwise nonisomorphic. For the latter, degree-neighbor profiles partition the graphs into buckets and an exhaustive adjacency-preserving bijection search compares graphs in each bucket. The files are grouped by disjoint edge counts. The table gives the observed counts by number of edges.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$e(P)$ & Roots & $e(P)$ & Roots & $e(P)$ & Roots\\
\midrule
55 & 2     & 60 & 98,310  & 65 & 33,889\\
56 & 11    & 61 & 328,318 & 66 & 2,787\\
57 & 123   & 62 & 537,352 & 67 & 127\\
58 & 4,320 & 63 & 470,900 & 68 & 0\\
59 & 26,441& 64 & 195,434 & 69 & 2\\
\bottomrule
\end{tabular}
\end{center}
\noindent Their total equals the published maximal count. Consequently the published count supplies completeness of the root list. The larger family of $3{,}892{,}126{,}874$ eligible classes reported in~\cite{BN} was not regenerated locally. Its cardinality is not used.

For an admissibly colored graph $Q$ and $S\subseteq V(Q)$, introduce a Boolean variable for the color of each edge from a new vertex to $S$. An edge $uv$ of color $i$ imposes the clause that the two new edges to $u$ and $v$ cannot both have color $i$. These clauses form a $2$-SAT instance. A coloring extends over the new vertex exactly when this instance is satisfiable. Suppose an eligible subgraph $H\subseteq Q$ has a triangle-free set $S$ on which the restricted coloring does not extend. Choose $S$ minimal for this property. Every vertex of $S$ has incident edges of both colors in $H[S]$, since otherwise a missing color could be assigned to its new edge after extending over $S$ minus that vertex.

The implication graph of the $2$-SAT instance has a variable whose two literals lie in one strongly connected component. Every implication has its contrapositive, so the component containing such a pair is closed under complementation. The variables represented in this component already give an unsatisfiable induced instance. Minimality therefore puts both literals of every variable of $S$ in that component. In particular, both directed implications between the two literals of any chosen vertex hold. Adding colored edges preserves these implications and the condition on both incident colors.

The local computation also establishes that $|S|\geq 8$. Such a minimal obstruction is nonbipartite, since assigning opposite colors on the two sides extends any coloring, and it has minimum degree at least two by the incident-color condition. The local programs enumerate all triangle-free nonbipartite graphs through order $7$, remove those of minimum degree below two, and check every two-coloring of each remaining graph against every assignment of colors to the new edges. No obstruction occurs. One implementation builds triangle-free graphs by adding a vertex with an independent neighborhood and removes isomorphs by canonical form. An independent implementation starts with induced odd cycles and grows them by independent neighborhoods, compares graphs by explicit bijections, and uses bit sets to cover all edge colorings by the assignments that extend. Global color reversal halves the coloring search. These checks cover all edge colorings of the neighborhood, including any that could arise by restricting an admissible coloring of $H$.

There is also an elementary upper bound $|S|\leq 13$. A triangle-free graph on six vertices has an independent triple. A triangle-free graph on nine vertices with no independent four would have all degrees at most three, while a vertex of degree at most two would have at least six nonneighbors and hence belong to an independent four. All nine degrees would therefore be three, contradicting the parity of the degree sum. Finally, a triangle-free graph on fourteen vertices has an independent five. A vertex of degree at least five gives one in its neighborhood, and otherwise its nonneighbors include nine vertices containing an independent four. Since $\alpha(H)\le4$, every triangle-free subset of $H$ has at most thirteen vertices.

\smallskip
\noindent\textit{The deletion certificate.}
For each root $P$, the verifier explores edge-deletion nodes $Q$ equipped with an explicitly supplied admissible coloring. We allow deletion of any number of the remaining edges. The original implementation used the lower bound of $48$ edges in Table~6 of~\cite{BN}. The replay used here removes that cutoff. A deletion mask records the edges removed from $P$. The supplied certificate gives additional colorings indexed by such masks, and the verifier checks each coloring whenever it is used.

At a node, first mark an edge as compulsory if deleting it creates an independent set of five vertices or makes the cone admissibly colorable. An eligible descendant must retain every marked edge, because both failures persist under further deletions. Enumerate sets $S$ of size from $8$ to $13$ that induce no triangle among the compulsory edges. Prune a set unless every vertex sees both colors and the two implications hold for one fixed vertex in the current coloring. The preceding argument shows that these tests retain every possible minimal obstruction in every eligible descendant.

For each surviving $S$, choose a triangle of $Q[S]$ and branch on deletion of one of its edges. The branches are made disjoint by fixing the earlier edges of that triangle in later branches. Continue until $S$ is triangle-free, discarding a branch if a five-vertex independent set appears, or a vertex of $S$ loses all incident edges of one color. At a triangle-free node, test the two implications again. If both remain, test the eligibility conditions that can fail along a deletion path. A nonedge without a common neighbor, an independent set of size five, or an admissible coloring of the cone rules out every further descendant. The cone test enumerates the two possible classes of spoke colors. Each class must induce a triangle-free graph. Its internal edges have the color opposite to the spokes of that class. A triangle using both classes has one such fixed edge, leaving only $2$-SAT constraints on the crossing edges.

At a fixed parent, the verifier may omit a branch with deletion mask $M$ as already covered only if it has finished checking an earlier node with mask $M'\subseteq M$. It records $M'$ only after the earlier node fails an eligibility test or its recursive check returns successfully. Every eligible descendant of the later node is also a descendant of the earlier one.

If a surviving obstruction requires no additional deletion, the verifier rejects. For each uncovered eligible branch, it checks the supplied admissible coloring at the current deletion mask and recurses. Each recursive call removes at least one edge, so we argue by induction on the number of remaining edges. Fix an eligible descendant. If the current coloring fails on a triangle-free neighborhood there, a minimal obstruction leads to a covered recursive node containing that descendant. The induction hypothesis supplies a coloring that works for every triangle-free neighborhood of that descendant.

The verifier reads adjacency and blue-edge masks for the roots and cumulative deletion and blue-edge masks for the recursive certificates. The run without a density cutoff checks all roots. It reports $4{,}448{,}519$ node visits, including repeated visits, and $8{,}473{,}945$ rejections by the eligibility tests. An alternative implementation checks the same certificates using a different triangle order and a separate cone test, as described in Section~\ref{sec:replay}.
\end{proof}

\section{The bipartite bound and the first packing reductions}\label{sec:small}

For a graph $G$, let $\nu(G)$ be the maximum number of pairwise disjoint independent sets of four vertices. The results in this section apply to a finite simple $K_4$-free graph $G$ satisfying $G\to(3,3)$. We first bound the size of an induced bipartite subgraph, then specialize to order 21. The finite calculations below use the extension principles of Section~\ref{sec:extensions}. Their counts distinguish visits from isomorphism classes. The recorded verification runs and the corresponding source programs are in the computational archive.

\begin{lemma}\label{lem:bipartite}
Every induced bipartite subgraph of $G$ has at most $|V(G)|-12$ vertices.
\end{lemma}
\begin{proof}
Suppose that the bipartite subgraph has independent parts $A$ and $B$ and at most 11 vertices lie outside it. Add isolated vertices to the remaining induced graph to obtain a $K_4$-free graph $C$ of order 11. It suffices to give an admissible coloring for every choice of edges from $A\cup B$ to $C$ and between $A$ and $B$ that preserves $K_4$-freeness. Each neighborhood in $C$ of an outside vertex is triangle-free. When $a\in A$ and $b\in B$ are adjacent, their common neighborhood in $C$ is independent.

The verifier generates all $K_4$-free graphs up to order 11 by adding a vertex with triangle-free neighborhood. For coverage, a target can be generated by removing a minimum-degree vertex that minimizes the sum of $16^{\deg u}$ over its neighbors, with all ties retained. In the parent, degrees are at least $d-1$ and vertices of degree $d-1$ must belong to the new neighborhood. These necessary conditions do not discard the chosen deletion. Canonicalization only identifies matrices that become equal under vertex permutations, and the twin reductions use actual automorphisms. The generation gives 2,894,632 representatives at order 10 and 163,788,306 visits at order 11. Visits can represent the same isomorphism class.

For 106,843,520 visits the verifier finds a set $T\subseteq V(C)$ such that no edge of $C[T]$ belongs to a triangle of $C$ and $C-T$ is bipartite. An admissible coloring of $K_2+C$ follows by making the edge of $K_2$ red, giving its two vertices blue rays to $T$, and giving the first vertex red rays to one part of $C-T$ and blue rays to the other, with colors reversed for the second vertex. In $C$ color all edges incident with $T$ red and all remaining edges blue. A red triangle in $C$ would use an edge of $C[T]$, and a blue one would lie in $C-T$. A triangle through either added vertex is safe by the independent parts and the choice of rays. Pulling this coloring back along the contraction of $A$ and $B$ colors $G$.

A further 56,938,383 visits have a checked cut certificate of Section~\ref{sec:extensions}, which colors all edges between $A$ and $B$ red. The remaining 6,403 visits have explicit neighborhood certificates. For each one the checker verifies an admissible coloring of $C$, ray vectors on both sides for a covering collection of triangle-free neighborhoods, and the ordered prohibitions needed to color every edge between the parts. Coverage is checked by branching on a triangle and deleting each of its vertices in turn. Every triangle-free set survives on some branch. Thus each visit admits an extension, a contradiction to $G\to(3,3)$.
\end{proof}

\begin{corollary}\label{cor:alpha-n17}
If $G$ has $n$ vertices, then $\alpha(G)\le n-17$.
\end{corollary}
\begin{proof}
For $n\ge16$, suppose that $A$ is independent of size at least $n-16$. Choose $A'\subseteq A$ of size $n-16$. Lemma~\ref{lem:sixteen} gives an independent set of five vertices in $G-A'$. Its union with $A'$ induces a bipartite graph on $n-11$ vertices, contrary to Lemma~\ref{lem:bipartite}. If $n<16$, adding isolated vertices would give a counterexample of order $16$, already excluded by the same argument with $A^\prime=\varnothing$.
\end{proof}

This proves Theorem~\ref{thm:main}.

\subsection{Forcing disjoint four-sets}
At order $21$ the corollary gives $\alpha(G)\le4$. Conversely, the elementary recurrence $R(s,t)\le R(s-1,t)+R(s,t-1)$ and $R(3,4)\le9$ give $R(4,4)\le18$, so $\alpha(G)=4$. We call an independent four-set an independent quadruple.

\begin{lemma}\label{lem:paley17}
If $A$ is independent and $|V(G)\setminus A|=17$, then $4\le\alpha(G-A)\le5$.
\end{lemma}
\begin{proof}
An independent six-set outside $A$ would induce, together with $A$, a bipartite graph on $n-11$ vertices. Lemma~\ref{lem:bipartite} excludes this. If $G-A$ has no independent four-set, then it is the unique $K_4$-free graph of order 17 with independence number at most three, the Paley graph $P_{17}$. The accompanying enumeration also checks this uniqueness by continuing the generation of $K_4$-free graphs with independence number at most three. It yields 130,816, 640, 2 and 1 canonical forms at orders 14 through 17, respectively, and compares the last form with $P_{17}$.

Represent $P_{17}$ on $\mathbb Z/17\mathbb Z$ with differences $\pm1,\pm2,\pm4,\pm8$. Color differences $\pm1,\pm4$ red and the others blue. The verifier checks all triples and finds this coloring admissible. It enumerates the triangle-free vertex sets by size, finding 51 of size eight and none of size nine. No larger triangle-free set can exist, since it would contain a triangle-free nine-set. For each such set the verifier finds rays from an outside vertex that preserve admissibility. Every neighborhood of a vertex of $A$ in $P_{17}$ is triangle-free, and the rays for the vertices of $A$ can be chosen independently since $A$ is independent. This yields an admissible coloring of $G$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:thirteen}
Let $C$ be a $K_4$-free graph of order 13 and let $G$ be a $K_4$-free graph partitioned into independent sets $A,B$ and the induced subgraph $C$. An admissible coloring of $G$ exists in each of the following cases.
\begin{enumerate}
\item $\alpha(C)\le3$ and $|A|\le4$.
\item $\alpha(C)\le4$ and $C$ is maximal $K_4$-free.
\item $\alpha(C)\le4$ and $e(C)\ge45$.
\end{enumerate}
\end{proposition}
\begin{proof}
The first calculation adds vertices with triangle-free neighborhoods and with no independent triple among the nonneighbors of the new vertex. These conditions enforce the two forbidden configurations involving that vertex. The minimum-degree deletion rule used in Lemma~\ref{lem:bipartite}, with ties preserved, gives coverage. The run has 1,449,166 parents at order 12 and 1,509,321 final visits, representing 1,184,231 canonical classes. The cut test succeeds on 435,401 visits. For the other 1,073,920 visits the checker verifies 1,072,227 single certificates and 1,693 families. In a family, every member serves every maximal triangle-free neighborhood on side $B$. The checker proves that the failure sets for any four neighborhoods on side $A$ do not cover the family. Hence one common core coloring serves all vertices of both parts. The run checks 1,101,826 core colorings and 73,527,352 coloring and maximal-neighborhood pairs, with repetitions.

For the second calculation, each maximal $K_4$-free target is obtained from a completed parent. After deleting a minimum-degree vertex with neighborhood $S$, complete the parent to a maximal $K_4$-free graph. Every added edge has both ends in $S$, because adding it to the target creates a $K_4$ containing the deleted vertex. Branching on the edges of each triangle in $S$ recovers a triangle-free $S$. Along a branch containing the target, maximality forces the reconstructed graph to equal the target. The final test checks maximality directly. The run finds 36,874 maximal graphs of order 13, of which 24,984 have independence number at most four. The cut test handles 9,966 of these and explicit ordered-prohibition certificates handle the other 15,018.

For the third calculation, start with those maximal graphs and delete edges level by level, retaining graphs of independence number at most four and identifying equal canonical matrices. Every required graph is covered because it can be completed to a maximal $K_4$-free graph, and reversing such a completion preserves the independence bound at every step. The run covers 2,941,489 classes with 45 through 53 edges. The cut test handles all but 61,876, for which single ordered-prohibition certificates are checked. The certificates are checked on each graph at its own edge level. These three counts overlap and are not added together. The checkers verify positive witnesses directly, including coverage of triangle-free neighborhoods and the conditions for the extensions described in Section~\ref{sec:extensions}.
\end{proof}

One consequence concerns the equality case of Theorem~\ref{thm:main}. Suppose that $|A|=n-17$ for an independent set $A$ and $\alpha(G-A)=4$. Then every independent four-set $B$ of $G-A$ extends to a disjoint second four-set in $G-A$, and $e(G-(A\cup B))\le44$. Indeed, apply Proposition~\ref{prop:thirteen} with $B$ as the side of size four. The size of $A$ is immaterial.

\begin{corollary}\label{cor:three}
Suppose $|V(G)|=21$. Every pair of disjoint independent four-sets extends to a third such set. The induced graph remaining after deletion of any such pair has at most 44 edges and is not maximal $K_4$-free.
\end{corollary}
\begin{proof}
Let $A,B$ be any disjoint independent four-sets and put $C=G-(A\cup B)$. Then $\alpha(C)\le4$. Proposition~\ref{prop:thirteen} excludes $\alpha(C)\le3$, so $C$ contains an independent four-set. The remaining two cases of the proposition give $e(C)\le44$ and exclude maximality. Lemma~\ref{lem:paley17} applied to any independent four-set ensures that such a pair exists.
\end{proof}

\subsection{A vertex deletion and five color classes}
The next test shows, in particular, that $\chi(G-x)\ge6$ for every vertex $x$ of an arrowing $K_4$-free graph with independence number at most four.

\begin{proposition}\label{prop:fiveclasses}
If $G$ is $K_4$-free, $\alpha(G)\le4$, and $G-x$ is properly five-colorable for some vertex $x$, then $G$ admits an admissible edge coloring.
\end{proposition}
\begin{proof}
Let $V_1,\ldots,V_5$ be the independent color classes. If $x$ misses a class, put it in that class and color edges between classes by a red five-cycle and its blue complement. Both color graphs on the classes are triangle-free. Otherwise put $F=G[N(x)]$ and $F_i=N(x)\cap V_i$. The graph $F$ is triangle-free with independence number at most four. The elementary bounds $R(3,3)=6$ and $R(3,4)=9$ imply $|V(F)|\le13$. Indeed, a vertex of $F$ has at most four neighbors, and if $|F|\ge14$ it has at least nine nonneighbors, which contain an independent four-set that can be joined to it.

The verifier enumerates such $F$ and their partitions into five nonempty independent classes. It checks all six five-cycle color patterns up to color exchange, together with all admissible ray assignments from $x$. It visits 1,925,672 partitions and leaves 909 cases. In each remaining case it identifies a class $I$ meeting $N(x)$ in exactly two vertices $y,z$. It colors the other four classes according to a red path and its blue complement, and considers the ray choices from $x$ compatible with that coloring. The nonneighbors of $x$ in $I$ can be added using the corresponding fifth class of the five-cycle.

For $y$ put $E=G[N(y)]$, $Q=E-x$ and $K=N(y)\cap N(x)$. In $E$ the neighborhood of $x$ is exactly $K$, an independent set determined by $F$. The graph $E$ is triangle-free, has order at most $13$ and has independence number at most four. The checker uses rooted graphs $E$ and partitions of $Q$ into the other four classes. In class $V_j$ one must use the prescribed vertices of $K\cap V_j$ and at most $4-|F_j|$ additional vertices, since each additional vertex misses $x$. All identifications of the prescribed vertices within a class are allowed.

Let $a,b\subseteq K$ be the blue targets from $x,y$ respectively. Given a valid choice of rays from $y$ to $Q$, the edge $xy$ can be colored precisely when
\[
 a\cap b=\varnothing\quad\text{or}\quad a\cup b=K.
\]
If $|K|\le1$ this always holds, and rays to $Q$ exist by completing the path to the cycle. If $Q$ meets at most three classes, include empty classes to reach three. Up to color exchange the edges of the class pattern on these three have just one red pair $U,V$. Write $W$ for the third class. Give red to rays into $K$ or $W$ and blue to the others. A red triangle through $y$ would require an edge inside $K$, and a blue one would require a blue ray to $W$. Thus the rays on $K$ can be uniform, which again permits $xy$.

For the other rooted neighborhoods the checker records which rows fail to extend through $y$, and does the same for $z$. A failure depends only on the chosen path and the projection of the rays from $x$ to the corresponding $K$. Contained failure sets can be dropped in favor of supersets. For every pair of possible failure sets, one for each of $y,z$, the computation finds a common surviving row. The two extensions are compatible because $y,z$ are nonadjacent. Even pairs of neighborhoods that may not coexist in a graph are allowed. Two separately implemented checks reproduce the neighborhood counts and resolve all 909 cases. In the recorded partition counts, the residual cases at orders 10, 11, 12 and 13 are 36, 24, 355 and 494, respectively. All are resolved by the common-row check.
\end{proof}

\begin{corollary}\label{cor:packing}
If $|V(G)|=21$, then $3\le\nu(G)\le4$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:paley17} and Corollary~\ref{cor:three} give three disjoint independent four-sets. Five such sets would cover all but one vertex and provide a proper five-coloring of its deletion. Proposition~\ref{prop:fiveclasses} excludes this.
\end{proof}

\section{The nine-vertex census and initial extreme lists}\label{sec:nine}

Let $G$ have order $21$, be $K_4$-free, have independence number $4$ and satisfy $G\to(3,3)$. Let $\nu$ be the maximum number of pairwise disjoint independent quadruples. The preceding reductions give $\nu\in\{3,4\}$. If $A,B,J$ are disjoint independent quadruples, write $H=G-(A\cup B\cup J)$ and $C=G-(A\cup B)=H\cup J$, where $C$ is induced. The graph $C$ has at most $44$ edges and is not maximal $K_4$-free. The computations below give necessary conditions on $H$. A surviving type is not asserted to occur in such a graph $G$.

\begin{lemma}\label{lem:nine-census}
There are $81{,}321$ isomorphism types of $K_4$-free graphs $H$ on nine vertices with $\alpha(H)\leq4$. Of these, $7{,}413$ contain two disjoint independent quadruples. Subsequent positive coloring certificates reduce the remaining list to $67{,}495$ types, comprising $14{,}398$ with independence number $3$ and $53{,}097$ with independence number $4$.
\end{lemma}

The census constructs graphs by adding a vertex of minimum degree. Its neighborhood in the parent must be triangle-free, while its nonneighbors cannot contain an independent quadruple. Every target graph has a minimum-degree vertex whose deletion meets these conditions, and in the reconstructed graph each remaining vertex has at least the new vertex's degree. Thus recursive generation loses no target. Isomorphic outputs are merged using adjacency-preserving canonical representatives. A pair of disjoint independent quadruples in $H$, together with $A,B,J$, would give five disjoint quadruples, already excluded.

For the first coloring test, form a model $M$ by adding to $H$ one independent vertex for each triangle-free set $S\subseteq V(H)$ meeting every independent quadruple of $H$. These are necessary conditions for the neighborhood in $H$ of each vertex of $J$. A cut certificate as in Section~\ref{sec:extensions} on $M$ applies to the actual $C$, since vertices of $J$ with equal neighborhoods may be represented by independent twins of the same model vertex. The cut properties are preserved under such duplication and deletion. The positive certificates give an admissible coloring of $G$. A first search, with all added model vertices on one side of the cut, certifies $4{,}886$ types. A further search allowing both sides certifies $542$ more. Only positive certificates are used, so completeness of the search for certificates is unnecessary.

There is a second test when $H$ contains an independent quadruple $T$. Put $R=H-T$. The four quadruples $A,B,J,T$ are disjoint and $\alpha(R)\leq3$. If $R$ is complete multipartite, its parts have size at most three and it has at most three parts, because $R$ is $K_4$-free. On five vertices this leaves precisely $K_{2,3}$, $K_{1,1,3}$ and $K_{1,2,2}$. For each of these graphs a finite model supplies an admissible coloring. The model has a separate independent class for each of the four quadruples, with one representative for every triangle-free neighborhood in $R$. Representatives in distinct classes are adjacent whenever their common neighborhood in $R$ is independent. Every actual cross-edge appears in the model, since otherwise two adjacent common neighbors would form a $K_4$ with its endpoints. The certificate checks every model triangle meeting $R$ and every triangle outside $R$ whose three neighborhood sets have empty intersection. A triangle of actual outside vertices with a common neighbor in $R$ would form a $K_4$, so every actual triangle is covered. Repeated neighborhoods cause no difficulty because the actual vertices occupy independent classes. Applying this test to every $T$ removes $985$ additional types.

\begin{center}
\begin{tabular}{lr}
\toprule
Stage & Types remaining \\
\midrule
Initial census & 81,321 \\
No two disjoint quadruples in $H$ & 73,908 \\
First and second cut searches & 68,480 \\
Complete multipartite five-vertex remainders & 67,495 \\
\bottomrule
\end{tabular}
\end{center}

For $\nu=3$, every residue has independence number $3$. For $\nu=4$, a residue obtained by deleting three members of a fixed four-quadruple packing has independence number $4$. Other choices of three quadruples in the same graph may leave independence number $3$, so the two lists have different quantifiers.

\begin{proposition}\label{prop:nine-four}
Suppose $\nu=4$. For any fixed packing of four independent quadruples, one of the four residues obtained by deleting three of them has at most $17$ edges. If $H$ has the minimum number of edges among all residues containing an independent quadruple, its type lies in a list of $31{,}986$ graphs. Before the minimum is imposed, a local list of $49{,}672$ types contains every residue with independence number $4$.
\end{proposition}

Consider a fixed packing of four quadruples with five-vertex remainder $R$. There are exactly $24$ isomorphism types of $K_4$-free graphs on five vertices with independence number at most three. This count is checked against all $2^{10}$ labelled graphs. The three complete multipartite types have already been excluded. One further type, numbered $22$ in the computation, is $K_{2,3}$ with an additional edge $uv$ in the part of size three. The edge $uv$ already has two common neighbors in $R$. Its common neighborhood in $G$ is independent and has at most four vertices, so at most two of the four outside quadruples contain a common neighbor of $u$ and $v$. After reordering, the first two classes contain none. A model with the same cross-edge rule as above and this restriction on the first two classes has a verified admissible coloring for all relevant triangles. Hence type $22$ is excluded. Its model has $105$ vertices, $3{,}339$ edges and $33{,}566$ checked triangles.

For the twenty remaining types, bound the number of edges from $R$ to the sixteen outside vertices. In a $K_4$-free graph with independence number four, each vertex has degree at most $13$ and each edge has at most four common neighbors. For a partition of $R$ into cliques, a singleton $\{u\}$ contributes at most $13-d_R(u)$ incidences. A clique $Q$ of size two or three contributes at most
\[
  16+\sum_{uv\in E(Q)}\bigl(4-|N_R(u)\cap N_R(v)|\bigr).
\]
Indeed, if an outside vertex has $k$ neighbors in $Q$, then $k\leq 1+\binom{k}{2}$. When $R$ contains a five-cycle, summing the corresponding pair bounds around the cycle and dividing by two gives another bound. The best of these integer bounds, denoted by $b_R$, gives an average of at most $e(R)+b_R/4$ edges over the four graphs induced by $R$ and one outside quadruple. Direct checking of the twenty types gives
\[
 e(R)+\left\lfloor b_R/4\right\rfloor\leq17.
\]

The local list is constructed before the minimum is chosen. Families of cut schemes, described in Section~\ref{sec:exchange}, first exclude $1{,}792$ of the $53{,}097$ types. Type $22$ occurs as a five-vertex remainder in $1{,}915$ initial types and accounts for $1{,}580$ further exclusions after overlap. For compatibility, fix an independent quadruple $T$ in $H$ and put $R=H-T$. For any outside quadruple $J$, the graph $R\cup J$ is another nine-vertex residue containing an independent quadruple. It must therefore occur in the list already obtained. The verifier tabulates, for every labelling of $R$, all one-, two-, three- and four-row neighborhood projections supplied by graphs in that list. Repetitions are retained. A partial selection of neighborhoods for $J$ is impossible if its projection is absent for any choice of $T$. The table is built before this compatibility test, so its use is not circular. Certified coverage of the remaining possible selections excludes $53$ further types, leaving $49{,}672$.

Now choose $H$ with minimum $e(H)$ among residues containing an independent quadruple. Such a choice exists in the four-quadruple case, and the averaging argument gives $e(H)\leq17$. For every independent quadruple $T\subseteq H$, the five-vertex graph $R=H-T$ is one of the twenty remaining types. Each graph $R\cup J$, with $J$ one of the three quadruples outside $H$, is also eligible for the minimum. Thus the bound specific to $R$ must be at least $e(H)$. A sharper test applies the same clique and cycle inequalities to the twelve vertices outside $H$, using the degree and common-neighbor budgets left after all of $H$ has been exposed. The average over the three outside quadruples must again be at least $e(H)$. The stages and their recorded counts are
\[
  49{,}672\ \longrightarrow\ 39{,}861\ \longrightarrow\ 35{,}078\ \longrightarrow\ 31{,}986,
\]
where the successive filters impose $e(H)\leq17$, the bound for each five-vertex type, and the twelve-vertex budget.

\begin{proposition}\label{prop:nine-three}
Suppose $\nu=3$. Every nine-vertex residue $H$ satisfies $13\leq e(H)\leq21$, and its type lies in a list of $13{,}338$ graphs.
\end{proposition}

Here $\alpha(H)=3$. Indeed, an independent four-set would extend the packing, and $R(4,3)\le9$ forces an independent triple. For each of the three outside quadruples chosen as $J$, the graph $C=H\cup J$ has at most $44$ edges and contains no two disjoint independent quadruples. The latter condition is specific to $\nu=3$. In constructing $J$, a partial selection of $d$ independent vertices with neighborhoods $S_1,\ldots,S_d$ in $H$ is discarded if it already contains two disjoint independent quadruples with vertices of $H$. It is also discarded if
\[
 e(H)+\sum_{i=1}^{d}|S_i|+
 \left|V(H)\setminus\bigcup_{i=1}^{d}S_i\right|>44.
\]
The final term is necessary because every vertex of $H$ must have a neighbor in the completed quadruple $J$, otherwise it and $J$ would be independent. The tests of independence and triangle-free neighborhoods are also imposed at each partial selection.

For some types the computation uses fixed nonnegative integer weights $w(uv)$ on the edges of $H$. Let $c_D(uv)$ count common neighbors of $u,v$ in $D$, and put
\[
 P(J)=\sum_{uv\in E(H)}w(uv)c_J(uv),\qquad
 L=\sum_{uv\in E(H)}w(uv)\bigl(4-c_H(uv)\bigr).
\]
The three outside quadruples partition $V(G)\setminus V(H)$, so their costs sum to at most $L$. At least one choice of $J$ therefore satisfies $3P(J)\leq L$. The weights depend only on $H$. The two remaining quadruples retain their symmetric roles in the extension certificates, so it suffices to cover all selections obeying this inequality. For unweighted types all selections are covered. Families of cut schemes are applied as detailed in Section~\ref{sec:exchange}. The remaining completed graphs $C$ are handled by the ordered-prohibition certificates of Section~\ref{sec:extensions}, with graph isomorphisms checked by reconstructing adjacency under the supplied permutation. These are positive finite checks rather than claims about a solver's failure to find a coloring.

The census has no type with $\alpha(H)=3$ outside the range $9\le e(H)\le25$. The recorded verification excludes all $25$ types with $9\leq e(H)\leq12$ and all $272$ types with $22\leq e(H)\leq25$. Of the $14{,}101$ types with $13\leq e(H)\leq21$, it excludes $763$, leaving $13{,}338$. In the extreme ranges the run records $840{,}871$ exceptional selections checked against $447{,}248$ thirteen-vertex certificates, and $3{,}203{,}373$ selections omitted by the weight bound. These counts concern the finite verification and do not count graphs $G$.

\section{Excluding the remaining nine-vertex residues}\label{sec:exchange}

The remaining computation works with one fixed labelled $H$ at a time. An index refers to a representative in the nine-vertex list. We describe the coverage argument because an exclusion as a minimum, for example, cannot in general be used as an exclusion from the local list.

\subsection{Covering the choices for the third four-set}

For a partial choice of $d\le4$ vertices of $J$, let $S_1,\ldots,S_d$ be their neighborhoods in $H$. These sets may repeat. They are triangle-free and for every $I\subseteq\{1,\ldots,d\}$ we have
\[
 |I|+\alpha\left(H-\bigcup_{i\in I}S_i\right)\le4.
\]
Indeed, the chosen vertices can be combined with any independent set outside the displayed union. In particular every vertex of $H$ must be covered at completion. The partial edge bound of Proposition~\ref{prop:nine-three} therefore applies also for $\nu=4$. The prohibition on two disjoint four-sets in $C$ applies only for $\nu=3$.

Use at most one fixed weight vector per index within a test. As in Proposition~\ref{prop:nine-three}, one may choose the name $J$ so that $3P(J)\le L$. For example, for index $11293$ in the initial three-set calculation, the two nonzero weights are both $1$ and $L=8$, so only $P(J)\le2$ is needed. Nonnegativity allows pruning of a partial selection as soon as its cost is too high. It is essential to choose $H$ before permuting the three outside sets.

\paragraph{One cut for many extensions.}
A scheme lists a collection of allowed neighborhood types and supplies a cut coloring on $H$ with one new independent vertex per allowed type. The verifier expands this model and checks Lemma~\ref{lem:cut} on it. If all four neighborhoods belong to one scheme, deleting unused vertices and duplicating types gives a cut certificate on $C$. Indeed, deletion preserves the containment of blue neighborhoods, and every copy of a duplicated vertex has the same adjacencies, colors and cut side. Copies of the same type are nonadjacent. The test requires one scheme that serves all four choices simultaneously.

\paragraph{Exhaustion outside the schemes.}
Begin with all schemes still available. At a node with a surviving scheme, every uncovered completion must include a type rejected by that scheme. Branch on the first such type in a fixed order, keeping the schemes that accept the selected type. In a branch exclude only the earlier rejected types already handled by its siblings. The current type remains available, so multiplicities are preserved. When no scheme survives, enumerate all remaining choices subject to the necessary conditions. If four positions have been filled and some scheme survives, coverage has been proved. Induction on the number of unfilled positions now shows that every uncovered multiset is examined.

For a surviving complete choice, the verifier uses a cut or an ordered-prohibition certificate, possibly a family. A stored coloring is transferred only after equality of adjacency matrices under relabelling. Equality of a numerical graph invariant alone would be insufficient for this step.

\subsection{Exchanges and ranks}

For each independent four-set $U$ in $C$, exchange $J$ for $U$, leaving $A,B$ unchanged. The new residue $H'=C-U$ has
\begin{equation}\label{eq:exchange}
 e(H')=e(C)-\sum_{u\in U}d_C(u).
\end{equation}
There is no double counting because $U$ is independent. When $\nu=3$ every exchange supplies another residue on the current local list. When $\nu=4$ we call a residue \emph{extendible} if it contains an independent four-set. We use \eqref{eq:exchange} in this case only when $U$ has a disjoint independent four-set in $C$, exactly the condition that $H'$ be extendible.

\begin{lemma}[Ordered elimination]\label{lem:rank}
Fix a set of indices being tested in one block. The test may concern all occurrences, or only occurrences achieving a specified global minimum or maximum of the number of edges among extendible residues. Assign distinct finite ranks to the tested indices and rank $+\infty$ to the other allowed indices. If an occurrence under test exists, one can choose it so that each exchange subject to the same test has rank at least its own.
\end{lemma}
\begin{proof}
Among all occurrences under test in the same graph $G$, choose one of smallest rank and fix its labelled representative. If several representatives are available, minimize over them too. Permuting the names $A,B,J$ by the weight rule cannot change this choice of $H$. An exchange within the test that had a smaller rank would itself have been an available occurrence. This proves the assertion.
\end{proof}

For the minimum test with $e(H)=m$, any extendible $H'$ must have at least $m$ edges. At equality it must be an allowed minimum with sufficiently large rank. Above $m$ the local list and any previously proved upper bound suffice. The maximum test reverses the inequality and uses the lower bound for smaller residues. In the case $\nu=3$ we need only local membership, optionally strengthened by the rank rule within a block.

The implementations may use a permutation-invariant signature built from the multisets of degrees of neighbors at each vertex. A membership test rejects only an absent signature. A rank test retains the largest admissible rank for a signature, using a sentinel larger than every finite rank where necessary. Collisions can therefore leave extra cases for coloring. They cannot reject a valid exchange. Within a block the order is fixed in advance, so no calculation relies on an unproved exclusion of a later index.

\subsection{The case of three disjoint four-sets}

Start with the $13{,}338$ types in Proposition~\ref{prop:nine-three}. Each step below covers all remaining types in a specified edge range by the preceding search. In the last five steps, within each edge count the test uses Lemma~\ref{lem:rank}. Each output list is the input to the next step.

\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$e(H)$ & 13 & 21 & 14 & 20 & 15 & 19 & 16 & 18 & 17\\
\midrule
Removed & 71 & 530 & 255 & 1,456 & 757 & 2,600 & 1,695 & 3,214 & 2,760\\
\bottomrule
\end{tabular}
\end{center}

After the first two steps $12{,}737$ types remain, and after the next two there are $11{,}026$. The last five steps remove all of them. Any packing of three four-sets would have a residue, so $\nu=3$ is impossible.

\subsection{The case of four disjoint four-sets}

Now let $m$ and $M$ be the minimum and maximum of $e(H)$ over \emph{all} extendible residues in one putative $G$. Both extrema exist. Denote the local list of Proposition~\ref{prop:nine-four} by $\mathcal L$ and its initial list of possible minima by $\mathcal P$. The roles of these two lists are different even when they contain the same index.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Test for the minimum & Removed & Remaining in $\mathcal P$\\
\midrule
Initial list & & 31,986\\
$m=7,\ldots,12$ & 1,842 & 30,144\\
$m=17,16$ & 11,258 & 18,886\\
$m=15$, block A & 8,454 & 10,432\\
$m=15$, block B & 447 & 9,985\\
$m=15$, block C & 203 & 9,782\\
\bottomrule
\end{tabular}
\end{center}

The initial minimum list spans edge counts $7$ through $17$. The first two groups of tests leave $13\le m\le15$. In particular every extendible residue has at least $13$ edges. The three blocks for $m=15$ use the previous output for ties and the full local list for larger edge counts. Together they remove all $9{,}104$ possible minima at $15$.

A separate calculation starts from $\mathcal L$, whose largest edge count is $23$. The maximum tests eliminate, in descending order of edge count $23,22,21,20,19$, respectively $5,51,276,1{,}026,2{,}783$ possibilities for the maximum. These tests use the lower bound $m\ge13$. Consequently $M\le18$. The supplement also checks $M\ge15$, which is unnecessary for the following argument.

\paragraph{The last two series.}
There are $3{,}362$ possible minima at $13$ edges and $6{,}420$ at $14$. For each of these values $r$ start afresh with the same $9{,}782$ indices. Divide the indices with $e(H)=r$ into eleven consecutive blocks. In a block, choose a smallest-ranked occurrence as in Lemma~\ref{lem:rank}, assuming one exists with $m=r$. For every exchange leaving an extendible residue require $r\le e(H')\le18$. At equality with $r$ use the current list and rank test. Otherwise use $\mathcal L$. All remaining choices are covered by the extension tests. Thus the whole block can be removed from the list of possible minima.

\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$m$ & Indices & Multisets & Matrices & Cuts & Prohibitions\\
\midrule
13 & 3,362 & 68,157,100 & 55,702,986 & 34,501,246 & 21,201,740\\
14 & 6,420 & 48,106,235 & 41,327,920 & 21,802,240 & 19,525,680\\
\midrule
Total & 9,782 & 116,263,335 & 97,030,906 & 56,303,486 & 40,727,420\\
\bottomrule
\end{tabular}
\end{center}

The multisets counted here remain after the scheme and feasibility tests, including exchanges. Equal reordered matrices are merged only within a fixed index. The matrix column therefore sums per-index counts and does not count isomorphism classes of graphs on $21$ vertices. The prohibition column includes $23$ matrices using families with $657$ members in total. These families receive an additional check using strongly connected components for $2$-SAT.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:order}]
The first series leaves precisely the $6{,}420$ indices at $14$ edges. The second leaves precisely the $3{,}362$ indices at $13$ edges. The two outputs have empty intersection. Since a graph with $\nu=4$ must realize some minimum, this contradicts $\nu=4$. The preceding subsection excluded $\nu=3$, exhausting Corollary~\ref{cor:packing}. A smaller example could be padded to order $21$ with isolated vertices, preserving both $K_4$-freeness and arrowing.
\end{proof}

\section{Reproducibility and scope}\label{sec:replay}

The companion supplement consists of \texttt{folkman-verifier.zip} and eight data volumes \texttt{folkman-data-01.zip} through \texttt{folkman-data-08.zip}. \ifx\DataDOI\empty\else
The supplement is available at \href{https://doi.org/\DataDOI}{doi:\DataDOI}.
\fi
Extract the verifier and put the unopened volumes beside \texttt{verify.py}. For Theorem~\ref{thm:main} alone only volume 01 is needed. The following commands run from the extracted directory.
\begin{verbatim}
python3 -B verify.py --structural
python3 -B audits/run_all.py
OMP_NUM_THREADS=8 python3 -B audits/recheck.py
OMP_NUM_THREADS=8 python3 -B verify.py --full
\end{verbatim}
The first command runs both structural checks, including the deletion replay without a density cutoff. The two middle commands run the supplemental tests described below. The last replays the main checks for both theorems, including the two structural checks. It requires all eight volumes. The default summary check and the data-integrity check alone do not establish the theorems. The test platform used Linux x86-64, Python 3.12.16 and GNU g++ 14.2.0 with C++17 and OpenMP. No external SAT solver is required.

\paragraph{Correspondence with the calculations.}
The volume index \texttt{contents.tsv} identifies all thirty input archives. Volume 01 includes the eleven-vertex and deletion calculations, the Paley and thirteen-vertex checks, the five-color test and the first nine-vertex census. Volume 02 contains the initial local and extremal lists and the three-set branch. Volumes 03--06 include the first minimum and maximum calculations. The last two series use data from volumes 06--08. The program compares the lists passed from stage to stage, including the input to each of the two series and the entire local list. The $18$ preliminary packages and $22$ final blocks are identified in the supplement. Some original notes in Italian describe intermediate stages at which other cases were still open.

\paragraph{Supplemental checks.}
A separate scan compares all $2^{10}$ possible neighborhoods for each of $2{,}894{,}632$ ten-vertex parents with those accepted by the generator. The same comparison is performed at smaller orders, and the canonicalizer is instrumented to verify an adjacency-preserving permutation for each output through order ten. For the $6{,}403$ exceptional eleven-vertex visits, a second checker examines all $13{,}113{,}344$ subsets and directly tests $6{,}077{,}603$ pairs of ray assignments across the two sides. In the sixteen-vertex calculation, a sample of $3{,}420$ cone tests, including $600$ roots and $2{,}400$ edge-deleted subgraphs, was compared with a direct Boolean formulation having two clauses per triangle. All outcomes agreed.

The program \texttt{audits/deletion.cpp} separately reads the entire set of root and repair records used in the deletion proof. It checks distinctness by explicit isomorphism tests, solves the crossing-edge constraints by Boolean propagation with backtracking and branches on triangles in a different order. For an obstruction it checks reachability of all literals from both literals of a chosen vertex, a necessary condition by minimality. It may use a repair at a strict descendant of the current node that is a supergraph of the target. Each recursive step therefore adds a deletion. A completed node covers its descendants, so the two traversals need not have the same number of visits. The second traversal checks all $1{,}698{,}016$ roots and visits $3{,}502{,}123$ nodes. Both traversals rely on the same argument about minimal obstructions and on the local check through order seven.

\paragraph{Dependencies.}
The results rely on the correctness of the finite checks and the software used to execute them. The auxiliary tests cover selected components. They do not constitute a second implementation of the entire proof or a formal verification. The independence bound and Theorem~\ref{thm:order} additionally depend on the single published count in Section~\ref{sec:census}. Nothing in the local replay tests the separate lower bound reported in~\cite{YM}.

\paragraph{Use of AI tools.}
OpenAI ChatGPT and Codex were used extensively to develop mathematical arguments, design searches, generate and test programs and certificates, conduct auxiliary checks and draft the manuscript. The computational claims are accompanied by executable verification procedures.

\end{document}